\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Down-degree homomesy for trapezoid posets with four rows}
\hypersetup{pdftitle={Down-degree homomesy for trapezoid posets with four rows},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 22 December 2026}
\maketitle
\begin{abstract}
Dao, Wellman, Yost-Wolff, and Zhang conjectured that the expected down-degree of an order ideal of the trapezoid poset $T(a,b)$ is $ab/(a+b)$ for every distribution that is symmetric under toggling antichains, and proved this for $a\le3$. We give a complete proof for $a=4$ and all $b\ge4$. It follows that the down-degree is $4b/(4+b)$-mesic under rowmotion on the order ideals of $T(4,b)$. The case $a=4$ was announced in a 2019 manuscript of the same authors, on the basis of a finite check that is not recorded there, and it does not appear in their published paper.

The proof writes an order ideal by its four row lengths and expresses $(4+b)\,\mathrm{ddeg}-4b$ as an explicit integer combination of antichain toggles. The certificate consists of $54$ one-parameter families of antichains and $14$ families of single cells. A truncation argument reduces the identity for all $b$ to a finite computation. The whole argument is formalized in Lean~4. The case $a\ge5$ is not treated.
\end{abstract}

\section{Introduction and main result}
Let $b \ge 4$ be fixed. Following Dao, Wellman, Yost-Wolff, and Zhang~\cite{dao}, the trapezoid poset $T(4,b)$ consists of the pairs
\[
 T(4,b) = \{(r,c) : 1 \le r \le 4,\ r \le c \le 4 + b - r\}
\]
with the order induced from $\mathbb{Z}^2$ by $(r,c) \le (r',c')$ if and only if $r \le r'$ and $c \le c'$. Row $r$ has length $L_r = 5 + b - 2r$, so the row lengths are $b+3, b+1, b-1, b-3$ and $|T(4,b)| = 4b$. Let $J(T(4,b))$ be the set of order ideals. For $I \in J(T(4,b))$ the down-degree is $\mathrm{ddeg}(I) = |\max I|$, the number of maximal elements of $I$ (Section~6.1 of~\cite{dao}). Rowmotion sends $I$ to the ideal generated by the minimal elements of the complement of $I$~\cite[Definition~2.4]{dao}.

For an antichain $A$ of $T(4,b)$, Dao et al.\ define~\cite[Section~6.1]{dao}
\[
 T_A^+(I) = 1 \text{ if } A \cap I = \varnothing \text{ and } A \cup I \text{ is an ideal, else } 0,
\]
\[
 T_A^-(I) = 1 \text{ if } A \subseteq I \text{ and } I \setminus A \text{ is an ideal, else } 0,
\]
and $T_A = T_A^+ - T_A^-$. A distribution $\nu$ on $J(T(4,b))$ is toggle-on-antichains-symmetric if $E_\nu[T_A] = 0$ for every antichain $A$~\cite[Section~6.1]{dao}. Conjecture~6.3 of~\cite{dao} states that for every such $\nu$,
\[
 E_\nu[\mathrm{ddeg}] = \frac{ab}{a+b},
\]
with $(a,b)$ the parameters of $T(a,b)$. Lemma~6.2 of~\cite{dao} states that the uniform distribution on any rowmotion orbit is toggle-on-antichains-symmetric, so Conjecture~6.3 would imply that $\mathrm{ddeg}$ is $ab/(a+b)$-mesic under rowmotion.

\begin{theorem}\label{thm:main}
For every $b \ge 4$:
\begin{enumerate}
\item[(i)] For every toggle-on-antichains-symmetric distribution $\nu$ on $J(T(4,b))$,
\[
 (4+b)\, E_\nu[\mathrm{ddeg}] = 4b.
\]
\item[(ii)] The down-degree is $4b/(4+b)$-mesic under rowmotion on $J(T(4,b))$: every rowmotion orbit $O$ satisfies
\[
 (4+b) \sum_{J \in O} \mathrm{ddeg}(J) = 4b\,|O|.
\]
\end{enumerate}
In particular this proves the case $a = 4$, $b \ge 4$ of Conjecture~6.3 of~\cite{dao}. No case with $a \ge 5$ is proved.
\end{theorem}

In the Lean formalization (namespace \texttt{TrapezoidA4}), part~(i) is \texttt{expected\_ddeg\_eq} and part~(ii) is \texttt{ddeg\_mesic}. Both follow from \texttt{uniform\_toggle\_identity} (Corollary~\ref{cor:uniform} below), in which the coefficients do not depend on the ideal.

\paragraph{Relation to conjectures of Hopkins.}
Hopkins~\cite{hopkins} writes $T_{k,n}$ for $T(k,n-k)$, so $T_{4,b+4}=T(4,b)$, and his condition $k\le n/2$ becomes $b\ge4$. Conjecture~4.9 of~\cite{hopkins} asks, for a minuscule doppelg\"anger pair $(P,Q)$, for a bijection between the rowmotion orbits of $J(P)$ and $J(Q)$ that preserves (1) the orbit size and (2) the orbit sum of the down-degree. For the pair consisting of the $4\times b$ rectangle and $T(4,b)$, Theorem~1.1 of~\cite{dao} gives a bijection with property~(1). On the rectangle the down-degree is $4b/(4+b)$-mesic (Propp and Roby; see~\cite[Section~6.1]{dao}). With Theorem~\ref{thm:main}(ii), property~(2) holds for every bijection with property~(1). So Conjecture~4.9 of~\cite{hopkins} holds for this pair. This deduction uses the two cited results and is not part of the formalization.

Conjecture~3.10 of~\cite{hopkins} concerns the distributions on $J(T(4,b))$ obtained from multichains of every length. Theorem~\ref{thm:main}(i) covers only multichains of length one, that is, the uniform distribution. We computed the distributions on $J(T(4,4))$ given by a uniformly random member of a uniformly random multichain of length two, multichain of length three, or maximal chain. In all three, every single-cell toggle has mean zero and the expected down-degree is $2=4b/(4+b)$. But some toggles of larger antichains, such as $\{(1,3),(2,2)\}$, have nonzero mean, so these distributions are not toggle-on-antichains-symmetric and Theorem~\ref{thm:main} does not apply to them.

\paragraph{Earlier work on $a=4$.}
The published paper~\cite{dao} proves Conjecture~6.3 for $a\le3$ (Theorem~6.4 and Corollary~6.5 there); the cases $a=1$, $a=2$, and $a=b$ are attributed to~\cite{hopkins17}. The case $a=4$ was stated earlier, in Theorem~4.8 of a 2019 manuscript of the same authors~\cite{reu}. The argument there restricts an ideal to the cells with $i+j\le8$ and says that the resulting finite list can be checked; the check itself is not recorded, and the case $a=4$ is absent from the published version. We therefore do not claim the statement as new. The contribution of this note is a proof with an explicit certificate, checked by the Lean kernel.

A Zenodo record of November 2026 by Z.~He~\cite{zenodo} announced a proof for all $a$. The record was removed by the platform on 18~December 2026. We could not obtain its text and cannot comment on the argument.

\section{Profiles, toggles, and families}\label{sec:prof}
Write an ideal $I \in J(T(4,b))$ by its row lengths $p = (p_1, p_2, p_3, p_4)$, where $p_r$ is the number of elements of $I$ in row $r$. The profile conditions are
\[
 0 \le p_r \le L_r, \qquad p_{r+1} > 0 \Rightarrow p_r \ge p_{r+1} + 1 \quad (r = 1,2,3)
\]
(\texttt{IsIdealProfile}, \texttt{profileOf\_isIdealProfile}). Two formulas describe the statistics in these coordinates. First, the right-end cell of row $r$ is maximal if and only if $p_r > 0$ and ($r = 4$, or $p_{r+1} = 0$, or $p_{r+1} \le p_r - 2$), so
\[
 \mathrm{ddeg}(p) = \#\{r : p_r > 0 \text{ and } (r = 4 \text{ or } p_{r+1} = 0 \text{ or } p_{r+1} \le p_r - 2)\}
\]
(\texttt{ddegProfile}, \texttt{ddegProfile\_profileOf}). Second, writing $\mathrm{off}(r,c) = c - r$ for a cell $(r,c)$, the toggle indicators of an antichain $A$ are
\[
 T_A^-(p) = 1 \iff \forall (r,c) \in A:\ p_r = \mathrm{off}(r,c) + 1 \text{ and } \forall s > r,\ s \le c:\ p_s \le c - s,
\]
\[
 T_A^+(p) = 1 \iff \forall (r,c) \in A:\ p_r = \mathrm{off}(r,c) \text{ and } \forall t < r:\ p_t \ge c - t + 1,
\]
with $T_A = T_A^+ - T_A^-$ (\texttt{tminusProfile}, \texttt{tplusProfile}, \texttt{tdiff}, \texttt{tProfile\_profileOf}). The Lean definitions \texttt{tminusIdeal} and \texttt{tplusIdeal} are the ideal definitions of~\cite[Section~6.1]{dao} verbatim, and \texttt{tProfile\_profileOf} identifies the two descriptions on ideals.

The proof works with one-parameter families of antichains. A \emph{family} (\texttt{Fam}) consists of a distinguished row $\mathrm{last} \in \{1,2,3,4\}$, a list of pairs $(r,o)$ with $1 \le r \le 4$, two bounds $(\mathrm{lo}, \mathrm{hi})$, and a weight $w_0 + w_B B + w_t t$, where $B = b + 3$. At parameter $t$ the cell set is
\[
 A_f(t) = \{(\mathrm{last}, t)\} \cup \{(r, t + o) : (r,o) \in \mathrm{rest}(f)\}.
\]
The lower bound is a triple $(u,k,l)$ with $u \in \{0,5\}$, read as $x_u + k \le t + l$, where $x$ is the state vector below with $x_0 = 0$ and $x_5 = B$; the upper bound is read as $t + k \le x_u + l$. We say that $t$ is in range if both bounds hold (\texttt{Fam.inRange}). Writing $t^*(e) = p_{\mathrm{last}} + \mathrm{last} - e$ for $e \in \{0,1\}$, the family condition at $t^*(e)$ is a conjunction of comparisons $x_i + k \le x_j + l$ (an \texttt{Atom}), namely the two range comparisons (with $t$ eliminated by means of the distinguished cell $(\mathrm{last},t)$ when $u=0$, and by means of the last cell of $\mathrm{rest}(f)$ when $u=5$; \texttt{Fam.anchor}), and, for each cell, two comparisons that pin it relative to its predecessor in the list and a side condition (\texttt{Fam.cnf}, \texttt{cnf\_iff}). For $e = 1$ the side condition says that the cell is the last cell of its row in the ideal and that no cell above it in its column lies in the ideal; for $e = 0$ it says that the cell is the first cell of its row outside the ideal and that the cell below it in its column lies in the ideal (\texttt{minus\_cell}, \texttt{plus\_cell}, \texttt{Hit}). Well-formedness (\texttt{Fam.ok} with a parameter $m$) says that the cells are pairwise incomparable and that every cell of $A_f(t)$ lies in $T(4,b)$ whenever $t$ is in range and $m \le b + 3$ (\texttt{ok\_valid}, \texttt{ok\_antichain}).

\begin{lemma}[Family collapse, \texttt{fam\_collapse} and \texttt{fam\_span}]\label{lem:collapse}
Let $f$ be a well-formed family with parameter $m \le b + 3$, and let $x$ be the state of a profile $p$. Its guarded weight at the parameter $t^*(e)$ equals the single term $w_0 + w_B B + w_t t^*(e)$ if $A_f(t^*(e))$ is hit at level $e$, and $0$ otherwise. Summing over $t$ therefore gives, for every ideal profile $p$,
\[
 \sum_{t} [t \text{ in range}] \cdot (w_0 + w_B B + w_t t) \cdot T_{A_f(t)}(p)
 = \mathrm{at}_0(f,p) - \mathrm{at}_1(f,p),
\]
where $\mathrm{at}_e(f,p)$ is the guarded weight at level $e$ (\texttt{Fam.at}). In particular, every such difference is a fixed integer combination of antichain toggles, with coefficients independent of $p$ (\texttt{list\_span}).
\end{lemma}
\begin{proof}
For fixed $p$ and $e$, the hit condition forces $t = t^*(e)$: the distinguished cell $(\mathrm{last}, t)$ must satisfy $p_{\mathrm{last}} + \mathrm{last} = t + e$. Hence at most one parameter contributes, and its weight is $w_0 + w_B B + w_t t$ (this is \texttt{fam\_collapse}, using \texttt{aff\_val} for the evaluation of the affine weight). For $t$ in range, \texttt{tminus\_cellSet} and \texttt{tplus\_cellSet} identify the hit indicator with $T_{A_f(t)}^-(p)$ at level $e = 1$ and with $T_{A_f(t)}^+(p)$ at level $e = 0$. Subtracting the two levels gives the displayed identity, and each summand is an integer multiple of a single antichain toggle (\texttt{ToggleSpan.single}, \texttt{ToggleSpan.sum}), which gives the final assertion.
\end{proof}

\section{Two identities}
Write $B = b + 3$ and $\mathrm{target}(p)$ for the statistic counted by removals over the nine families \texttt{targetFam}: the six near-diagonal singletons $(r,c)$ with $r < c \le 4$, counted with coefficient $+1$, minus the three right-end pairs $\{m_r, m_{r+1}\}$ ($r = 1,2,3$), where $m_r = (r, 4 + b - r)$, counted with coefficients $-1, -2, -3$:
\[
 \mathrm{target}(p) = \sum_{r < c \le 4} T_{(r,c)}^-(p) - T_{\{m_1,m_2\}}^-(p) - 2\,T_{\{m_2,m_3\}}^-(p) - 3\,T_{\{m_3,m_4\}}^-(p)
\]
(\texttt{targetFam}; the closed form is the $e = 1$ level of Lemma~\ref{lem:collapse} applied to these nine families). For $e\in\{0,1\}$ let $\mathrm{cert}_e(p)$ and $\mathrm{cell}_e(p)$ denote the sums of the level-$e$ guarded weights over the 54 families of Table~\ref{tab:cert} (\texttt{certFam}) and over the 14 single-cell families of Table~\ref{tab:cell} (\texttt{cellFam}).

\begin{theorem}[Identity A, \texttt{target\_span}]\label{thm:A}
For $b \ge 5$ and every ideal profile $p$,
\[
 \mathrm{target}(p) = \mathrm{cert}_0(p) - \mathrm{cert}_1(p).
\]
Hence $\mathrm{target}$ is a fixed integer combination of antichain toggles, with coefficients independent of $p$.
\end{theorem}

\begin{theorem}[Identity B, \texttt{ddeg\_span}]\label{thm:B}
For $b \ge 4$ and every ideal profile $p$,
\[
 (4+b)\,\mathrm{ddeg}(p) - 4b = \bigl(\mathrm{cell}_0(p) - \mathrm{cell}_1(p)\bigr) + (4-b)\,\mathrm{target}(p).
\]
Hence $(4+b)\,\mathrm{ddeg} - 4b$ is a fixed integer combination of antichain toggles, with coefficients independent of $p$.
\end{theorem}

The proof of Theorem~\ref{thm:B} assembles the 14 single-cell families (well-formed with $m = 7 \le b + 3$) and, for $b \ge 5$, the scaled target $(b-4)\,\mathrm{target}$ supplied by Theorem~\ref{thm:A} (\texttt{value\_scale}: \texttt{scaledFam} is \texttt{targetFam} with each weight multiplied by $B - 7 = b - 4$). The sign is $b-4$ and not $4-b$ because the Lean proof moves this term to the left-hand side of Identity~B. For $b = 4$ the coefficient $4 - b$ is $0$, so Theorem~\ref{thm:A} is not needed; the same finite check proves Identity~B directly at $b = 4$. The four degree families \texttt{degFam} evaluate to $(4+b)\,\mathrm{ddeg}(p)$ (\texttt{deg\_value}), and the constant term $\langle 12,0,0,0,0,-4\rangle$ evaluates to $-4b$.

\begin{corollary}[\texttt{uniform\_toggle\_identity}]\label{cor:uniform}
There exist integers $c_A$, indexed by antichains $A$ of $T(4,b)$ and independent of the ideal, such that for every $I \in J(T(4,b))$,
\[
 (4+b)\,\mathrm{ddeg}(I) - 4b = \sum_A c_A\, T_A(I).
\]
\end{corollary}

Table~\ref{tab:cert} lists \texttt{certFam} exactly as it stands in the library. Rows 22 and 24 coincide, and rows 8 and 28 differ only in the sign of the weight and cancel, which leaves 51 distinct families. We evaluated both identities directly from the printed tables on all ideals of $T(4,b)$ for $4\le b\le7$ (Identity~A for $b\ge5$), as a check on the transcription.

{\small
\begin{longtable}{@{}rllll@{}}
\caption{The 54 families of \texttt{certFam}. The first cell listed is the distinguished one. Bounds are triples $(u,k,l)$ as in Section~\ref{sec:prof}. The families are well-formed with $m=8$, so the table is used for $b\ge5$.}\label{tab:cert}\\
\toprule
\# & Cells $A_f(t)$ & lower bound & upper bound & weight \\
\midrule
\endfirsthead
\toprule
\# & Cells $A_f(t)$ & lower bound & upper bound & weight \\
\midrule
\endhead
\bottomrule
\endfoot
1 & $(4,t),\ (3,t+1)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
2 & $(3,t),\ (2,t+2)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
3 & $(4,t),\ (2,t+1)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
4 & $(3,t),\ (2,t+1)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
5 & $(3,t),\ (2,t+2)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
6 & $(3,t),\ (2,t+1)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
7 & $(3,t),\ (1,t+2)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
8 & $(3,t),\ (2,t+1),\ (1,t+2)$ & $(0,4,0)$ & $(0,0,4)$ & $-1$ \\
9 & $(2,t),\ (1,t+2)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
10 & $(2,t),\ (1,t+3)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
11 & $(4,t),\ (1,t+1)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
12 & $(3,t),\ (1,t+1)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
13 & $(3,t),\ (1,t+2)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
14 & $(2,t),\ (1,t+1)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
15 & $(3,t),\ (2,t+1),\ (1,t+2)$ & $(0,3,0)$ & $(0,0,3)$ & $-1$ \\
16 & $(2,t),\ (1,t+2)$ & $(0,3,0)$ & $(0,0,3)$ & $2$ \\
17 & $(2,t),\ (1,t+3)$ & $(0,2,0)$ & $(0,0,2)$ & $1$ \\
18 & $(3,t),\ (1,t+1)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
19 & $(2,t),\ (1,t+1)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
20 & $(2,t),\ (1,t+2)$ & $(0,2,0)$ & $(0,0,2)$ & $1$ \\
21 & $(2,t),\ (1,t+1)$ & $(0,2,0)$ & $(0,0,2)$ & $1$ \\
22 & $(4,t),\ (3,t+1)$ & $(5,0,3)$ & $(5,3,0)$ & $1$ \\
23 & $(3,t),\ (2,t+1)$ & $(5,0,2)$ & $(5,2,0)$ & $1$ \\
24 & $(4,t),\ (3,t+1)$ & $(5,0,3)$ & $(5,3,0)$ & $1$ \\
25 & $(4,t),\ (3,t+1),\ (2,t+2)$ & $(5,0,4)$ & $(5,4,0)$ & $1$ \\
26 & $(4,t),\ (3,t+1),\ (2,t+3)$ & $(5,0,4)$ & $(5,4,0)$ & $1$ \\
27 & $(3,t),\ (2,t+2),\ (1,t+3)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
28 & $(3,t),\ (2,t+1),\ (1,t+2)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
29 & $(3,t),\ (2,t+1),\ (1,t+4)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
30 & $(3,t),\ (2,t+2),\ (1,t+4)$ & $(0,3,0)$ & $(0,0,3)$ & $1$ \\
31 & $(3,t),\ (2,t+1),\ (1,t+3)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
32 & $(3,t),\ (2,t+2),\ (1,t+3)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
33 & $(3,t),\ (2,t+1),\ (1,t+4)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
34 & $(3,t),\ (2,t+2),\ (1,t+4)$ & $(0,4,0)$ & $(0,0,4)$ & $1$ \\
35 & $(4,t),\ (3,t+1),\ (2,t+2),\ (1,t+3)$ & $(0,4,0)$ & $(5,5,0)$ & $1$ \\
36 & $(4,t),\ (3,t+1),\ (2,t+2),\ (1,t+4)$ & $(0,4,0)$ & $(5,5,0)$ & $1$ \\
37 & $(4,t),\ (3,t+1),\ (2,t+2),\ (1,t+5)$ & $(0,4,0)$ & $(5,5,0)$ & $1$ \\
38 & $(4,t),\ (3,t+1),\ (2,t+3),\ (1,t+4)$ & $(0,4,0)$ & $(5,5,0)$ & $1$ \\
39 & $(4,t),\ (3,t+1),\ (2,t+3),\ (1,t+5)$ & $(0,4,0)$ & $(5,5,0)$ & $1$ \\
40 & $(3,t),\ (2,t+1),\ (1,t+2)$ & $(0,3,0)$ & $(5,3,0)$ & $1$ \\
41 & $(3,t),\ (2,t+1),\ (1,t+3)$ & $(0,3,0)$ & $(5,3,0)$ & $1$ \\
42 & $(4,t),\ (2,t+1),\ (1,t+2)$ & $(0,4,0)$ & $(5,3,0)$ & $1$ \\
43 & $(4,t),\ (2,t+1),\ (1,t+3)$ & $(0,4,0)$ & $(5,3,0)$ & $1$ \\
44 & $(4,t),\ (3,t+1),\ (1,t+2)$ & $(0,4,0)$ & $(5,4,0)$ & $1$ \\
45 & $(4,t),\ (3,t+1),\ (1,t+3)$ & $(0,4,0)$ & $(5,4,0)$ & $1$ \\
46 & $(4,t),\ (3,t+1),\ (2,t+2)$ & $(0,4,0)$ & $(5,4,0)$ & $1$ \\
47 & $(4,t),\ (3,t+1),\ (2,t+3)$ & $(0,4,0)$ & $(5,4,0)$ & $1$ \\
48 & $(4,t),\ (3,t+1),\ (2,t+2),\ (1,t+3)$ & $(0,4,0)$ & $(5,4,0)$ & $-1$ \\
49 & $(2,t),\ (1,t+1)$ & $(0,3,0)$ & $(5,1,0)$ & $1$ \\
50 & $(3,t),\ (1,t+1)$ & $(0,4,0)$ & $(5,2,0)$ & $1$ \\
51 & $(4,t),\ (1,t+1)$ & $(0,5,0)$ & $(5,3,0)$ & $1$ \\
52 & $(3,t),\ (2,t+1)$ & $(0,4,0)$ & $(5,2,0)$ & $1$ \\
53 & $(4,t),\ (2,t+1)$ & $(0,5,0)$ & $(5,3,0)$ & $1$ \\
54 & $(4,t),\ (3,t+1)$ & $(0,5,0)$ & $(5,3,0)$ & $1$\\
\end{longtable}}

{\small
\begin{longtable}{@{}rllll@{}}
\caption{The 14 single-cell families of \texttt{cellFam}, with $B=b+3$. They are well-formed with $m=7$, so the table is used for $b\ge4$.}\label{tab:cell}\\
\toprule
\# & Cells $A_f(t)$ & lower bound & upper bound & weight $w_0+w_BB+w_tt$ \\
\midrule
\endfirsthead
\toprule
\# & Cells $A_f(t)$ & lower bound & upper bound & weight $w_0+w_BB+w_tt$ \\
\midrule
\endhead
\bottomrule
\endfoot
1 & $(1,t)$ & $(0,1,0)$ & $(0,0,1)$ & $12 - 4B$ \\
2 & $(1,t)$ & $(0,2,0)$ & $(0,0,2)$ & $25 - 7B$ \\
3 & $(1,t)$ & $(0,3,0)$ & $(0,0,3)$ & $22 - 6B$ \\
4 & $(1,t)$ & $(0,4,0)$ & $(0,0,4)$ & $19 - 5B$ \\
5 & $(1,t)$ & $(0,5,0)$ & $(5,1,1)$ & $-4 - 4B + 4t$ \\
6 & $(2,t)$ & $(0,2,0)$ & $(0,0,2)$ & $9 - 3B$ \\
7 & $(2,t)$ & $(0,3,0)$ & $(0,0,3)$ & $19 - 5B$ \\
8 & $(2,t)$ & $(0,4,0)$ & $(0,0,4)$ & $16 - 4B$ \\
9 & $(2,t)$ & $(0,5,0)$ & $(5,2,1)$ & $-7 - 3B + 4t$ \\
10 & $(3,t)$ & $(0,3,0)$ & $(0,0,3)$ & $6 - 2B$ \\
11 & $(3,t)$ & $(0,4,0)$ & $(0,0,4)$ & $13 - 3B$ \\
12 & $(3,t)$ & $(0,5,0)$ & $(5,3,1)$ & $-10 - 2B + 4t$ \\
13 & $(4,t)$ & $(0,4,0)$ & $(0,0,4)$ & $3 - B$ \\
14 & $(4,t)$ & $(0,5,0)$ & $(5,4,1)$ & $-13 - B + 4t$\\
\end{longtable}}

\section{Truncation and the finite check}
It remains to prove Identity~A (for $b \ge 5$) and Identity~B (for $b \ge 4$) for all $b$ at once. Both are equalities between guarded affine weights in the state vector
\[
 x = (0, p_1, p_2, p_3, p_4, B), \qquad B = b + 3,
\]
(\texttt{St}, \texttt{X}). Write the profile by its five gaps
\[
 g = (a_1, a_2, a_3, a_4, a_5) = (p_4,\ p_3 - p_4,\ p_2 - p_3,\ p_1 - p_2,\ B - p_1),
\]
so that $p_4 = a_1$, $p_3 = a_1 + a_2$, $p_2 = a_1 + a_2 + a_3$, $p_1 = a_1 + a_2 + a_3 + a_4$, and $B = a_1 + a_2 + a_3 + a_4 + a_5$ (\texttt{G}). The ideal conditions become $a_1 = 0$ or $a_2 \ge 1$; $a_1 + a_2 = 0$ or $a_3 \ge 1$; $a_1 + a_2 + a_3 = 0$ or $a_4 \ge 1$; and $a_4 + a_5 \ge 2$, $a_3 + a_4 + a_5 \ge 4$, $a_2 + a_3 + a_4 + a_5 \ge 6$, because $p_1 \le B$, $p_2 + 2 \le B$, $p_3 + 4 \le B$, $p_4 + 6 \le B$ (\texttt{profile\_steps}, \texttt{profile\_bounds}).

Every comparison occurring in either identity has the form $x_i + k \le x_j + l$ with $k \le l + C$ and $l + 1 \le k + C$ for a cap $C$ ($C = 6$ for Identity~A, $C = 7$ for Identity~B; \texttt{boundedA}, \texttt{boundedB}). Each state coordinate is a sum of a consecutive block of gaps: $x_0 = 0$, $x_4 = a_1$, $x_3 = a_1 + a_2$, $x_2 = a_1 + a_2 + a_3$, $x_1 = a_1 + a_2 + a_3 + a_4$, $x_5 = a_1 + \dots + a_5$. Hence $|x_i-x_j|$ is a sum of consecutive gaps, and the comparison says either that this sum is at most $l-k$, where $l-k\le C-1$, or that it is at least $k-l$, where $k-l\le C$. If one of the gaps in the sum is at least $C$, the first statement is false and the second is true, both before and after truncation. Otherwise truncation changes nothing. So truncating every gap at $C$ preserves every comparison (\texttt{atom\_trunc}, \texttt{evalCNF\_trunc}, \texttt{total\_trunc}).

\begin{lemma}[Truncation soundness, \texttt{value\_eq\_zero}]\label{lem:trunc}
Let $C \ge 6$ and $m$ be given, and suppose every comparison of a list of guarded affine terms is bounded by $C$. For a gap tuple $g = (a_1,\dots,a_5)$ satisfying the ideal conditions above and $a_1 + \dots + a_5 \ge m$ (this last condition is exactly $B \ge m$), let $L$ be the sum of the affine weights of the firing terms at the truncated tuple $\hat g = (\min(a_1,C), \dots, \min(a_5,C))$. If $L$ evaluates to $0$ at $\hat g$ and has slope $0$ along every gap direction that is truncated (that is, along gap $i$ whenever $\min(a_i, C) = C$), then the value of the term list at $g$ is $0$.
\end{lemma}
\begin{proof}
By truncation invariance the same terms fire at $g$ and at $\hat g$, so the total affine weight $L$ is the same at both. The value at $g$ is $L$ evaluated at $g$. Increasing a truncated gap $a_i$ from $C$ back to its original value increases each of $x_1, \dots, x_5$ in a consecutive block by the same amount; the slope of $L$ along gap $i$ is the sum of the corresponding coefficients ($c_1 + \dots + c_5$ for $a_1$, $c_1 + c_2 + c_3 + c_5$ for $a_2$, $c_1 + c_2 + c_5$ for $a_3$, $c_1 + c_5$ for $a_4$, and $c_5$ for $a_5$, where $L = c_0 + c_1 x_1 + \dots + c_5 x_5$). A zero slope therefore means that $L(g) = L(\hat g) = 0$ (\texttt{flat}, \texttt{slope\_mul}, \texttt{total\_val}).
\end{proof}

The families of Identity~A are well-formed with $m = 8$, so Identity~A is used for $b \ge 5$ (where $8 \le b + 3$); the families of Identity~B are well-formed with $m = 7$, and Identity~B is used for $b \ge 4$ (where $7 \le b + 3$). The finite check runs over all tuples in $\{0,\dots,C\}^5$ and skips those that are not truncations of admissible ones. A truncated tuple is kept (\texttt{admissible}) if it satisfies the ideal conditions above and either its sum is at least $m$ or one of its entries equals $C$. The ideal conditions survive truncation because $C\ge6$. For Identity~A there are $7^5=16{,}807$ tuples, of which $10{,}373$ are kept; for Identity~B there are $8^5=32{,}768$ tuples, of which $21{,}785$ are kept. As the gaps are fixed one at a time, terms whose firing is already refuted by the fixed coordinates are discarded (\texttt{alive}, \texttt{total\_stages}); this does not change the total (\texttt{total\_filter}). Each row is evaluated by the Lean kernel (\texttt{decide +kernel}): seven rows for Identity~A (\texttt{checkA0}--\texttt{checkA6}) and eight rows for Identity~B (\texttt{checkB0}--\texttt{checkB7}), the latter split into eight slices each (\texttt{checkSlice}). No \texttt{native\_decide} is used.

\begin{remark}
For $b<4$ the fourth row changes the picture. The definition gives $T(4,3)=T(3,4)$, which is covered by the case $a=3$, and $T(4,2)=T(3,3)$, where every orbit average is $3/2$ and not $4\cdot2/6$. So the formula fails at $b=2$, and $b\ge4$ is the natural range. Identity~A fails at $b=4$ for three profiles, $(6,4,2,0)$, $(7,4,2,0)$, and $(7,5,2,0)$; it is not needed there, because its coefficient $4-b$ vanishes.
\end{remark}

\section{From the identities to the main theorem}
The maximal elements of $\mathrm{Row}(I)$ are the minimal elements of the complement of $I$ (\texttt{maximalElems\_rowmotion}). Hence $T_A^+(J)=T_A^-(\mathrm{Row}(J))$ for every antichain $A$. Rowmotion permutes each orbit $O$ (\texttt{sum\_orbit\_rowmotion}), so
\[
 \sum_{J \in O} T_A^+(J) = \sum_{J \in O} T_A^-(\mathrm{Row}(J)) = \sum_{J \in O} T_A^-(J),
\]
and therefore $\sum_{J \in O} T_A(J) = 0$ (\texttt{sum\_orbit\_tdiff}). This is Lemma~6.2 of~\cite{dao}.

In Lean, \texttt{orbitOf} is defined as the image of $\{0, \dots, (4b)! - 1\}$ under the iterates of rowmotion. The theorems \texttt{orbitOf\_covers} and \texttt{mem\_orbitOf} show that this is the full orbit, using $|J(T(4,b))| \le (4b)!$ (\texttt{card\_ideals\_le}) and injectivity of rowmotion on ideals (\texttt{rowmotion\_injOn}).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{cor:uniform} gives integers $c_A$ independent of the ideal with $(4+b)\,\mathrm{ddeg}(I) - 4b = \sum_A c_A T_A(I)$ for all $I \in J(T(4,b))$. For part~(i), take expectations under $\nu$: each $E_\nu[T_A] = 0$ by toggle-on-antichains-symmetry, so $(4+b)E_\nu[\mathrm{ddeg}] - 4b = 0$ (\texttt{expected\_ddeg\_eq}). For part~(ii), sum over a rowmotion orbit $O$: each $\sum_{J \in O} T_A(J) = 0$ by the orbit computation above, so $(4+b)\sum_{J \in O}\mathrm{ddeg}(J) - 4b|O| = 0$ (\texttt{ddeg\_mesic}).
\end{proof}

\section{Formalization and scope}
The Lean~4~\cite{lean} formalization (Lean~\texttt{v4.36.0} with Mathlib~\cite{mathlib} tag \texttt{v4.36.0}) is publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{e7e37a6405686a464bea958f9b5e8ed998fed523}). It comprises twenty-four files (including the Check file) totalling $2{,}285$ lines, importing only narrow Mathlib modules, with no \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms. The finite evaluations are done by the Lean kernel through \texttt{decide +kernel}: the rows \texttt{checkA0}--\texttt{checkA6} and \texttt{checkB0}--\texttt{checkB7}, the bounds \texttt{boundedA} and \texttt{boundedB}, and the well-formedness of the two tables (inside the proofs of \texttt{target\_span} and \texttt{ddeg\_span}). The files are as follows.
\begin{itemize}\raggedright
\item \path{Proofs/TrapezoidA4_Defs.lean} (168 lines): definitions (\texttt{TrapElem}, \texttt{ideals}, \texttt{profileOf}, \texttt{ddeg}, toggles, \texttt{rowmotion}, \texttt{orbitOf}, \texttt{IsToggleSymmetric}, \texttt{expect}).
\item \path{Proofs/TrapezoidA4_Ideal.lean} (385 lines): the profile bridges \texttt{profileOf\_isIdealProfile}, \texttt{ddegProfile\_profileOf}, \texttt{tProfile\_profileOf}.
\item \path{Proofs/TrapezoidA4_Engine.lean} (402 lines): states, atoms, families; the lists \texttt{targetFam}, \texttt{certFam}, \texttt{scaledFam}, \texttt{cellFam}, \texttt{degFam}; truncation lemmas \texttt{atom\_trunc}, \texttt{total\_trunc}.
\item \path{Proofs/TrapezoidA4_Sound.lean} (80 lines): soundness of the finite check (\texttt{value\_eq\_zero}, \texttt{checkRow\_flat}, \texttt{flat}).
\item \path{Proofs/TrapezoidA4_Span.lean} (412 lines): the collapse lemma (\texttt{cnf\_iff}, \texttt{fam\_collapse}, \texttt{fam\_span}, \texttt{list\_span}) converting families to toggle combinations (\texttt{ToggleSpan}).
\item \path{Proofs/TrapezoidA4_Rowmotion.lean} (210 lines): \texttt{maximalElems\_rowmotion}, \texttt{rowmotion\_injOn}, \texttt{orbitOf\_covers}, \texttt{mem\_orbitOf}, \texttt{sum\_orbit\_rowmotion}, \texttt{sum\_orbit\_tdiff}.
\item \path{Proofs/TrapezoidA4_Slice.lean} (22 lines): \texttt{checkSlice} and \texttt{checkRow\_of\_slices}, splitting each Identity~B row into eight slices.
\item \path{Proofs/TrapezoidA4_RowA0.lean}--\path{Proofs/TrapezoidA4_RowA6.lean} (7 files, 9 lines each): \texttt{checkA0}--\texttt{checkA6}.
\item \path{Proofs/TrapezoidA4_RowB0.lean}--\path{Proofs/TrapezoidA4_RowB7.lean} (8 files, 31 lines each): \texttt{checkB0}--\texttt{checkB7}.
\item \path{Proofs/TrapezoidA4.lean} (218 lines): assembly; \texttt{target\_span} (Identity~A), \texttt{ddeg\_span} (Identity~B), \texttt{uniform\_toggle\_identity}, \texttt{expected\_ddeg\_eq}, \texttt{ddeg\_mesic}, \texttt{hopkins\_orbit\_average}.
\item \path{Proofs/Check/TrapezoidA4.lean} (77 lines): restates nine main statements, proves each by the library theorem of the same name, and runs \texttt{\#print axioms} on them and on \texttt{uniform\_toggle\_identity} and \texttt{mem\_orbitOf}.
\end{itemize}

All modules build without errors. The eleven theorems reported by \texttt{\#print axioms} depend only on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The eight Identity~B row files contain \texttt{set\_option Elab.async false}, which keeps the kernel evaluations from running at the same time and has no effect on what is proved.

The theorem \texttt{hopkins\_orbit\_average} in the library repeats \texttt{ddeg\_mesic} under the indexing of~\cite{hopkins}. Cases with $a\ge5$ and Conjecture~3.10 of~\cite{hopkins} for multichains of length at least two are not proved here.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed. Version~1 was reviewed with the assistance of Gemini (Google), and Version~2 incorporates the resulting corrections.


\begin{thebibliography}{9}
\bibitem{dao} Q.~V. Dao, J.~Wellman, C.~Yost-Wolff, and S.~W. Zhang, \emph{Rowmotion orbits of trapezoid posets}, Electron.\ J.\ Combin.\ \textbf{29} (2022), no.~2, Paper~P2.29. \url{https://doi.org/10.37236/9769}; \href{https://arxiv.org/abs/2002.04810}{arXiv:2002.04810}.
\bibitem{hopkins} S.~Hopkins, \emph{Minuscule doppelg\"angers, the coincidental down-degree expectations property, and rowmotion}, Exp.\ Math.\ \textbf{31} (2022), no.~3, 946--974. \url{https://doi.org/10.1080/10586458.2020.1731881}; \href{https://arxiv.org/abs/1902.07301}{arXiv:1902.07301}.
\bibitem{hopkins17} S.~Hopkins, \emph{The CDE property for minuscule lattices}, J.\ Combin.\ Theory Ser.~A \textbf{152} (2017), 45--103. \url{https://doi.org/10.1016/j.jcta.2017.06.006}.
\bibitem{reu} Q.~V. Dao, J.~Wellman, C.~Yost-Wolff, and S.~W. Zhang, \emph{Homomesy and rowmotion on the trapezoid poset}, manuscript, 17 November 2019. \url{https://www-users.cse.umn.edu/~reiner/REU/DaoWellmanYostWolffZhang2019.pdf}.
\bibitem{zenodo} Z.~He, \emph{Coupled transfers on trapezoid posets}, Zenodo, 30 November 2026. \url{https://doi.org/10.5281/zenodo.24668302}. Record removed on 18 December 2026.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Comput.\ Sci., vol.~12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\end{thebibliography}
\end{document}